\documentclass[11pt]{article}
\usepackage[letterpaper,left=0.90in,right=0.90in,top=0.82in,bottom=0.72in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,fancyhdr,graphicx}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\newtheorem{theorem}{Theorem}

\newcommand{\D}{\mathbb D}\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}

\allowdisplaybreaks
\begin{document}
\begin{center}
{\LARGE The log-periodic correction for matrix corona inverses}\\[5pt]
{\large Ordered decimal blocks and a one-disk lower construction}\\[8pt]
Rui Hao
\end{center}
\begin{abstract}
We determine the normalized second term in the worst norm of an analytic matrix
left inverse with ordered decimal defect caps. The correction is a nonconstant
log-periodic function given by a Green potential extremum. A moving-pole estimate
gives the upper bound. The lower bound realizes discretized extremal measures by
finite analytic matrices on one disk; it preserves all ordered caps and uses one
extra row. Finite linear programs with explicit tail bounds enclose the full
correction curve. The construction also gives a uniform remainder logarithmic
in the phase scale.
\end{abstract}

The preceding preprint, \emph{Log-periodic Green extremals and ordered defect
bounds for matrix corona inverses} (Hexagon 2612.02796v1), proved the
scalar and finite-product results and gave a one-sided matrix estimate.
The present work proves the matching matrix lower bound for decimal
blocks and determines the resulting matrix correction across a full
period.

Let $(d_i)_{i\ge1}$ consist of $10^{2l}$ copies of $10^{-2l}$ for each $l\ge1$, in order.
For analytic $F:\D\to\C^{m\times n}$, $m\ge n$, impose throughout the disk
\[
 \tfrac12 I\le F^*F\le I,\qquad
 \lambda_i(I-F^*F)\le d_i,\qquad 1\le i\le n,
\]
where eigenvalues are in decreasing order. Let $C_{n,10}$ be the supremum over these matrices
of the infimum of $\|L\|_\infty$ over bounded analytic left inverses $L$.
Write
\[
 K=\sum_{i=1}^n-\log(1-d_i),\qquad T=\log K .
\]
For $u=10^j$, put $c_n=T/(2u^2)$. To define the phase function, let
\[
 A_0(x)=\sum_{10^l\le x,\ l\in\mathbb Z}100^l,\qquad
 G(z,y)=\log\left|\frac{z+\bar y}{z-y}\right|,
 \qquad U^\nu(z)=\int G(z,y)\,d\nu(y).
\]
The Green kernel is on the right half-plane. For positive Borel measures on $(0,\infty)$ set
\begin{equation}\label{var}
 V(c)=\max\left\{2\int y^{-1}\,d\nu(y):
    \nu((0,x])\le A_0(x),\ U^\nu(x)\le c\quad\text{for every }x>0\right\}.
\end{equation}
This is the scalar extremum in [1]. It is finite, positive, locally Lipschitz and
concave in $c$, and $V(100c)=10V(c)$.

\begin{theorem}\label{main}
Uniformly for $1/2\le c_n\le101$ as $u=10^j\to\infty$,
\[
 \log C_{n,10}=\frac{K+T}{2}+uV(c_n)+O(\log u).
\]
The lower estimate holds already with $m=n+1$. In particular, for every $c\in[1,100]$ and
every sequence with $c_n\to c$, the normalized correction converges to
\[
 H(c)=\frac{V(c)}{\sqrt{2c}}.
\]
The endpoint values agree, and $H(5)>0.6027$ whereas $H(35)<0.5320$.
\end{theorem}
Each phase occurs by taking $n$ at the end of $\lfloor e^{2cu^2}\rfloor$ complete blocks;
the first $b$ complete blocks contribute $b+O(1)$ to $K$.
The numerical inequalities in the theorem already follow from explicit measures.
For $c=5$, give $[1,11/10]$ unit uniform mass. Its potential is at most
$1+\log44<5$ on its support and no larger away from it, and its moment is $20\log(11/10)$.
For $c=35$, the contribution below $10$ is at most $20/9$ by the staircase.
For $y\ge10$, $2/y=U^{\lambda_{10}}(y)$ for a positive measure of mass $2/(10\pi)$
(Lemma~4 of [1]); hence the remaining moment is at most $7/\pi$.

\section{Uniform upper estimate}
We use the Hardy and Green estimates of [1, Section~7], in the framework of
Treil and Wick [2], with the same $K,T$ and row ordering. Here we give the quantitative part of the upper estimate that replaces its
weak-limit argument. With $A=F^\top$, let $D=I-AA^*$ and list its positive rescaled
poles at each $z$ as $y_i=(u\sqrt{\lambda_i(D)})^{-1}$. The ordered caps give
$y_i\ge10/u$ and $u^{-2}\#\{y_i\le x\}\le A_0(x)$. Put mass $u^{-2}$ on each pole
$y_i\le2u$, spread uniformly over the complex disk of radius $u^{-10}$ centered there.
Call the resulting measure $\sigma_z$.

The constrained Green-energy maximization and half-disk comparison of [1, Section~7.2]
give a submeasure $\eta_z\le\sigma_z$ of potential at most
$c'=c_n+C\log u/u^2$ throughout the half-plane and a positive harmonic majorant
$Y_z$ with $\int_\D Y_z(1/u)\,d\omega(z)\le3$. For the tested resolvent $f_z$ they give
\begin{equation}\label{uppercomparison}
 \log\|f_z(1/u)\|\le\tfrac12\log Y_z(1/u)+u^2U^{\eta_z}(1/u)+O(1).
\end{equation}
All constants in this step are uniform on the displayed compact interval for $c_n$.
Write $\eta=\eta_z$.  To transfer it onto the positive real axis, independently average
$w\mapsto |w|e^s$ with $s$ uniform on $[1/u,2/u]$. Each new point lies to the right
of the original pole of its disk, so the cumulative bound by $A_0$ is preserved.
If $v=\log(x/|w|)-s$ and $\theta=\arg w$, the increase in the kernel over translating
by $w\mapsto e^s w$ is bounded by
\[
 C\theta^2+\tfrac12\log\bigl(1+C\theta^2/v^2\bigr).
\]
This follows from the kernel formula
$\frac12\log[(\cosh v+\cos\theta)/(\cosh v-\cos\theta)]$.
The integral of the logarithm on the whole real line is $O(|\theta|)$.
The angular error is $O(u^{-9})$ and the total mass is $O(u^2)$; thus the increase
after averaging is $O(u^{-6})$ in the potential, uniformly at every real $x$.
The complex translates each already satisfy the cap $c'$.

Call the projected measure $\bar\eta$. The cumulative bound near zero, starting at
$10/u-u^{-10}$, gives $\int |w|^{-3}\,d\eta=O(u)$ by subdivision into geometric intervals.
Taylor expansion at $1/u$ and the change of moment give
\[
 u^2 U^\eta(1/u)=2u\int\Re(w^{-1})\,d\eta+O(1)
 \le u J(\bar\eta)+O(1)\le uV(c_n)+O(1),
 \qquad J(\mu)=2\int y^{-1}\,d\mu.
\]
In the middle inequality use $(\E e^{-s})^{-1}=1+O(1/u)$ and the uniform bound on
$J(\bar\eta)$. In the last use local Lipschitz continuity of $V$ on positive compact
intervals. Squaring and integrating \eqref{uppercomparison}, then using the Hardy
duality and analytic right inverse realization of [1, Section~7.4], proves
\[
 \log C_{n,10}\le(K+T)/2+uV(c_n)+O(1).
\]
No selection of measurable maximizing submeasures is needed: the final majorant does
not depend on the choice of $\eta_z$.

\section{Discretization and strict matrix slots}
We use the maximizing measure for the \emph{current} budget $c_n$, so no rate of
approach to a phase is assumed. Write $\nu$ for this measure. Existence follows by
the staircase at zero and the uniform bound
\[
 \nu([r,10r])\le
  c_n\big/\log\bigl((\sqrt{10}+1)/(\sqrt{10}-1)\bigr),
\]
obtained by testing at $\sqrt{10}r$. These also bound the moment in $(0,a)$ by $O(a)$
and in $(b,\infty)$ by $O(1/b)$, uniformly in $c_n$. Discard these tails with
$a=20/u$, $b=u$, multiply the remaining mass by $1-1/u$, and average its
dilations $y\mapsto e^s y$ over $1/u\le s\le2/u$. Denote the result by $\sigma$.
Then $J(\sigma)=V(c_n)+O(1/u)$, $U^\sigma\le(1-1/u)c_n$,
and $\sigma$ has mass $O(\log u)$. Its density in logarithmic coordinates is at
most $Cu$, by the bound on each tenfold interval. Its ordinary density is at most
$Cu^2$, since the support is in $[20/u,2u]$.

Use the leftmost quantiles at levels $i/u^2$, $i=1,\ldots,\lfloor u^2\sigma((0,\infty))\rfloor$.
Delete the first two points, and list the rest as $y_1<\cdots<y_N$. The empirical measure
$\mu_u=u^{-2}\sum_i\delta_{y_i}$ differs in cumulative mass from $\sigma$ by at most
$3/u^2$. The points are separated by at least a constant times $u^{-4}$. Hence for
fixed $i$ the kernel $k_i(y)=\min\{G(y_i,y),8\log u\}$ changes no off-diagonal value.
It has variation at most $16\log u$. Integration by parts gives
\begin{equation}\label{resbudget}
 \sum_{j\ne i}G(y_i,y_j)
 =u^2\int k_i\,d\mu_u-8\log u
 \le u^2 (1-1/u)c_n+O(\log u)
 =T/2-c_n u+O(\log u).
\end{equation}
The diagonal is removed explicitly; the cumulative estimate is used only on the
bounded truncated kernel.

For each $y_i$ prescribe a defect $s_i^2=(uy_i)^{-2}$. The test for assignment to the
original slots uses the pre-shift positions $z_i=y_i e^{-1/u}$.
Their cumulative count is at most
$\max\{0,\lfloor u^2(1-1/u)A_0(x)\rfloor-2\}$ through $x$.
For $10/u\le x\le2u$, summing the original blocks with $10^l/u\le x$
gives exactly $u^2 A_0(x)-100/99$ slots. All those blocks fit within the original
dimension; their count is $O(u^4)$, while $K=\exp(2c_n u^2)$ and $n\ge K/2$.
There are no pre-shift points below $10/u$. Thus assigning by order to the first
$N=O(u^2\log u)$ slots gives
\[
 d_i\ge e^{2/u}s_i^2,\qquad d_i-s_i^2\gtrsim u^{-5},
 \qquad |s_i^2-s_j^2|\gtrsim u^{-9}\quad(i\ne j).
\]
These are strict, genuine finite caps. The loss in total logarithmic defect on
these slots is between zero and $\sum_{i\le N}-\log(1-d_i)=O(\log u)$.
This last bound uses only the block count and does not require the optimizing
measure to saturate any particular staircase step.

Put $S_0=\diag(s_i)$ and $p_i=u^{-3}$. Set
\[
 P=\prod_i\frac{1+s_i}{1-s_i},\qquad
 c_i=2s_i\prod_{j\ne i}\frac{s_i+s_j}{s_i-s_j}.
\]
A further cumulative integration by parts gives $J(\mu_u)=J(\sigma)+O(1/u)$.
The staircase bound gives $\int y^{-3}\,d\mu_u=O(u)$, so $\sum s_i^3=O(1)$
and
\begin{equation}\label{ProdRes}
 \log P=uV(c_n)+O(1),\qquad
 \max_i|c_i|\le\sqrt K\,e^{-\kappa u}
\end{equation}
for an absolute $\kappa>0$, the latter by \eqref{resbudget}.
\section{A boundary test}
Use $A=F^\top$ with $n$ rows, $n+1$ columns.  Write $H=AA^*$, $d=\det H$,
$\Phi=A^*H^{-1}$ and let $j(A)$ be the column of signed maximal minors. Thus
$Aj=0$ and $\|j\|^2=d$. For any vector $v$ define
\[
       g=Av,\qquad v=\Phi g+j\beta,\qquad \beta=j^*v/d.
\]
If $A,v$ are analytic on the closed disk and $G$ is any bounded analytic right inverse,
$Gg-v=j b$ for a bounded analytic scalar $b$: divide locally by a nonzero minor, using
$d\ge e^{-K}$. For $\ell(z)=z$, $\int_{\T}\ell b=0$, so normalized circle integrals satisfy
\begin{equation}\label{test}
 \left|\int_{\T}\ell\beta\right|
 \le \|G\|_\infty\left(\int_{\T}\|Av\|^2\right)^{1/2}
                 \left(\int_{\T}|\ell|^2/d\right)^{1/2}.
\end{equation}

We first build a finite sequence of conditional analytic disks.  Each new circle variable
$w$ is uniform and independent of the past.  Initially take $\ell$ to be one such variable,
leave it fixed thereafter, and start at $v=\Phi g$.  On every disk select an analytic
$v_{\rm loc}(w)$ with $A(w)v_{\rm loc}(w)=g(w)$ and $v_{\rm loc}(0)=\Phi g$ at the
old state.  Set $v(w)=v_{\rm loc}(w)+j(A(w))\beta_{\rm old}$.  Then
\[
 \beta_{\rm new}=\beta_{\rm old}+\frac{j(A(w))^*v_{\rm loc}(w)}{d(w)} .
\]
Consequently $-\E(\ell\beta_{\rm end})$ is the sum of the expected local increments
$\mathcal L=-\E_w[\ell\,j(A(w))^*v_{\rm loc}(w)/d(w)]$.
Section~\ref{flatten} realizes all three terminal integrals in \eqref{test} to arbitrary
accuracy on a single disk.

\section{The active update law}
For a current positive active square root $S$ let $L$ solve $SL+LS=pp^*$.
Initially $L_{ik}=p_ip_k/(s_i+s_k)$ is positive definite. Write $M=(SL)^{-1}$.
For the Cauchy matrix $C_{ik}=1/(s_i+s_k)$ one has
$(C^{-1})_{ik}=c_ic_k/(s_i+s_k)$ and $C^{-1}{\bf1}=(c_i)_i$.
These follow by partial fractions of $\prod(z-s_i)/(z+s_i)$,
including its derivative at each zero. Thus, initially,
\begin{equation}\label{norm}
 \|M\|\le K e^{-\kappa u},\qquad
 \|MS_0p\|=\|L^{-1}p\|\le\sqrt K\,e^{-\kappa u}.
\end{equation}
For a real step $x$ put
\[
 J=(L-xS^{-1}/2)^{-1},\qquad h=Jp,\qquad S'=S+xJ.
\]
Direct multiplication gives
\begin{equation}\label{cay}
 S'^2=S^2+xhh^*,\qquad
 S'=(I+xM/2)(I-xM/2)^{-1}S,\qquad S'L'=SL .
\end{equation}
Indeed $Jpp^*J=JS+SJ+xJ^2$, and $L'=J^{-1}-(x/2)S'^{-1}$
is self-adjoint with $S'L'=SL$, so it solves the next Lyapunov equation.
This preserves $M$ exactly. Also $J^{-1}S'J=ph^*-S$, whence
\[
 R(z)=\frac{\det(z-S')}{\det(z+S)}=1-h^*(z+S)^{-1}p.
\]

Here and below take at most $\lceil K^{20}\rceil$ signed steps, each
$|x|\le C_0K^{-11}$, and stop when $|r|=|\sum x|$ first reaches $T^2/K$.
All partial sums, including the last, are then bounded by $T^2/K+C_0K^{-11}$.
The commuting product $Q$ of the Cayley factors has logarithm bounded in norm by
\[
 \|M\||r|+O\left(\sum\|xM\|^3\right)
 \le (T^2+1)e^{-\kappa u}+O(K^{-10}e^{-3\kappa u}).
\]
The bound holds for every prefix. Starting from $S_0$, it proves inductively that
$S=QS_0$ stays positive and changes by less than any inverse power of $u$.
Indeed $I-xM/2$ is invertible, $J$ is self-adjoint and the new $S'$ is within the same
bound.  Moreover
$h=(I-xM/2)^{-1}QMS_0p$, so with $H_a=I-S^2$,
\begin{equation}\label{small}
 Z=h^*H_a^{-1}h=o(K),\qquad
 R(-1)=(1+o(1))P,\qquad R(1)=(1+o(1))P^{-1}.
\end{equation}
For the determinant estimates, the log error is at most a constant times $N$ times
the operator perturbation. This use of $MS_0p$, rather than $\|M\|\|S_0p\|$, is essential.

\section{Maintaining the ordered caps}
Take the last row of a complete block of length in $[K^{10},100K^{10})$ and
all subsequent complete blocks as a reserve. Its logarithmic caps are
$\gamma_1\ge\cdots\ge\gamma_m$, where $\gamma=-\log(1-d_i)$;
write $B_s=\sum_{i=1}^s\gamma_i$.
Then $\gamma_1\asymp K^{-10}$, $\gamma_2\le\gamma_1/100$ and $B_m=K-O(\log K)$.
With $L_0=\lceil K^{13}\rceil$ put $B_* =B_{m-L_0}-1/K$,
so $B_m-B_*=o(1)$ because the final block has exponentially many rows.
On the other rows outside the active block use $(1-1/K)$ times their log caps,
losing at most one in total. They remain fixed until the end.
Initialize $H$ by these blocks, taking for example $A=(H^{1/2}\ \ 0)$,
and $g=p$ on the active block and zero elsewhere.

At each main step the reserve has $s$ rows carrying log defects $\theta\gamma_i$,
$1\le i\le s$, with
\[
        \theta=(B_*-t)/B_s,\qquad (s,t)_{\rm initial}=(m,0).
\]
We shall keep $m-L_0\le s\le m$ and $0\le t\le K/2+o(1)$,
so $1/3<\theta\le B_*/B_{m-L_0}<1$.
An X step spends the first row of defect $\delta=1-e^{-\theta\gamma_1}$,
increments $t$ by $b=\theta\gamma_1$ and decreases $s$ by one.
The surviving reserve is restored from $\theta(\gamma_2,\ldots,\gamma_s)$
to $\theta'(\gamma_1,\ldots,\gamma_{s-1})$, with
$\theta'=\theta(B_s-\gamma_1)/B_{s-1}$.

The target has the same sum and dominates each source prefix, since
\begin{equation}\label{prefix}
 (\gamma_1-\gamma_s)(1-B_k/B_{s-1})\ge\gamma_{k+1}-\gamma_s
          \qquad(1\le k<s).
\end{equation}
For $B_k\le B_{s-1}/2$ use $\gamma_2\le\gamma_1/100$.
Otherwise $\gamma_{k+1}\le e^{-cK}$ for an absolute $c>0$, since every block
contributes at most two. If $\gamma_{k+1}>\gamma_s$, the remaining sum includes
almost the entire last block, so the left side is $\gtrsim K^{-11}$;
if equality holds the claim is immediate.

Match each early deficit with later surplus in index order using \eqref{prefix}.
Each row only receives or only donates. To move log mass $v$ from the second row
to the first for current log defects $a_1\ge a_2$, use the disk on orthogonal row
directions
\[
 \begin{pmatrix}e^{-a_1/2}&cw\\0&e^{-a_2/2}\end{pmatrix},
 \qquad c^2=e^{-a_1-v}+e^{-a_2+v}-e^{-a_1}-e^{-a_2}.
\]
Its squared singular values have fixed product and increasing sum in $|w|$,
so each log defect stays between its endpoints. Rechoose the orthonormal frame
on the boundary. These are left shears of determinant one on reserve rows,
where $g=0$; $v_{\rm loc}=\Phi g$ is constant and the increment is zero.
Throughout, each defect can be matched to a distinct cap. Sorting then gives
the required ordered inequalities. Frames are only coordinates at a history:
each disk is implemented in the original coordinates with that frame fixed.

\section{Two disk increments}
Let $e_0=j(A)/\sqrt d$ in the domain and $e_b$ the unit vector of the first reserve row
in the codomain. Use the current active frame to embed $p,h,S$ and related matrices;
the active part of $g$ is $p$, its reserve part zero. A previously spent row can
carry an arbitrary component of $g$ in a zero-defect direction.
The complex step parameter $C$ below satisfies $|C|^2\le 5/(4K)$.
Set $\alpha=K^{-8}$.

\paragraph{X.}
Take $x=\delta|C|^2$, $\rho=\sqrt{\delta(1-|C|^2 Z)}$ and
\[
 N_w=I-w\sqrt\delta C e_b h^*S H_a^{-1},\qquad
 A(w)=N_w A+\rho w e_b e_0^*,\qquad
 g(w)=g+w\sqrt\delta C e_b .
\]
On the active and spent rows the defect is
\[
 V_wV_w^*+\delta(1-|w|^2)e_be_b^*,\qquad
 V_w=\begin{pmatrix}S\\w\sqrt\delta C h^*\end{pmatrix}.
\]
On the boundary, $V_w^*V_w=S'^2$ and $V_w^*g(w)=S'p$.
Thus $V_w S'^{-1}$ transports the active frame, and the remaining direction
has zero defect. Inside the disk the block is a compression of
$V_1V_1^*\oplus\delta$ using the last two coordinates with weights
$w,\sqrt{1-|w|^2}$. Since $\delta$ lies below the active spectrum,
the first $N$ eigenvalues are bounded by the active boundary eigenvalues,
and the last by $\delta$.

Take $v_{\rm loc}(w)=\Phi N_w^{-1}g(w)$. The minors obey
$j(A(w))=\sqrt d(e_0-\rho w\Phi e_b)$.
This follows by factoring the disk as a left shear and right multiplication by
$I+\rho w\Phi e_b e_0^*$, both of determinant one. On $|w|=1$,
$d(w)/d=(1-xZ)/(1-\delta)$. Substitution gives
\[
 \mathcal L_X=
 \frac{\ell C\delta\sqrt{1-|C|^2 Z}}{\sqrt d(1-xZ)}
 \left(1+h^*S H_a^{-1}p\right).
\]
The factor in parentheses is $(R(-1)+R(1))/2$.

\paragraph{Y.}
Take $x=-\alpha^2|C|^2$. Let $D_w$ act by
$\diag[\exp(\alpha\gamma_i w/B_s)]$ on the reserve, and by the identity elsewhere.
Use $A(w)=D_wA-\alpha w\overline C h e_0^*$, $g(w)=g$.
The active defect is the segment from $S^2$ to $S'^2$ parametrized by $|w|^2$,
and the reserve has $t$ replaced by $t+2\alpha\Re w$.
Take $v_{\rm loc}=\Phi g$. Then
\[
 j(A(w))=e^{\alpha w}\sqrt d(e_0+\alpha w\overline C\Phi h),
 \qquad d(w)=d|e^{\alpha w}|^2(1-xZ)\quad(|w|=1).
\]
Using $\int_\T \bar w e^{-\alpha w}=-\alpha$ gives
\[
 \mathcal L_Y=\frac{\ell C\alpha^2}{\sqrt d(1-xZ)}h^*H_a^{-1}p,\qquad
 h^*H_a^{-1}p=\frac{R(-1)-R(1)}2.
\]
Both readouts are real and $(1+o(1))P/2$ by \eqref{small}.

\section{Controlling the signed sum}
Run X if $t<2\alpha$ and Y otherwise. Stop at the first occurrence of
$t\ge K/2$, $\sum_X b\ge K$, $|r|\ge T^2/K$ or $\lceil K^{20}\rceil$ main steps.
Then $0\le t\le K/2+2\alpha$ and there are $O(K^{11})<L_0$ X steps:
until the first putative violation, $b\gtrsim K^{-10}$, which precludes it.
Choose, with $\sgn 0=0$,
\[
 C_X=\bar\ell\sqrt{(1-\sgn(r)/4)/K},\qquad
 C_Y=\bar\ell e^{-t/2}\sqrt{(1+\sgn(r)/4)/K}.
\]
They satisfy all bounds on $x$ used above. Write $W=\delta$ on X and
$W=e^{-t}\alpha^2$ on Y. For $Z_0=Kr+e^{-t}$ the conditional estimates are
\[
 \E_{\rm past}\Delta Z_0=-\tfrac14\sgn(r)W+O(\alpha W),\qquad
 |\Delta Z_0|\lesssim\alpha,\qquad
 \E_{\rm past}(\Delta Z_0)^2\lesssim W .
\]
On X use $e^{-b}=1-\delta$ and $t<2\alpha$; on Y use
$\E_w e^{-2\alpha\Re w}=1+\alpha^2+O(\alpha^4)$.
For $s_0=\pm1$, a fixed small $\lambda>0$ therefore gives
$\E_{\rm past}\exp(\lambda s_0\Delta Z_0)\le1$ while $s_0 r>0$,
by Taylor's inequality. At the first step of such an excursion
$s_0Z_0\le 1+O(\alpha)$, since $K|x|=O(\alpha)$.
Stop this exponential supermartingale at the end of the excursion or the global
stop. A union over possible starts and signs bounds the chance of a signed-sum exit by
$O(K^{20})\exp[-\lambda(T^2-3)]=o(1)$.
The conditional drift of $t^2$ on Y is $2\alpha^2$, and on X it is nonnegative.
Thus the expected Y count is $O(K^{18})$ and the time exit also has probability $o(1)$.

Bounded stopping and zero drift of $t$ on Y give $\E t_{\rm end}=\E\sum_X b$.
If $p_1,p_2$ denote the probabilities of the two ordinary exits, counted disjointly,
then $p_1+p_2=1-o(1)$ and this common expectation is at least
$\max\{Kp_1/2,Kp_2\}\gtrsim K$. At X times $t<2\alpha$, the reserve log sum is
$B_*-t$, and the active log determinant has moved by $o(1)$. Thus
$d^{-1/2}\ge e^{K/2-C_1\log u}$. Since $\delta\asymp b$, the X contributions sum in expectation
to at least $(\sqrt K e^{K/2}P)u^{-C}$ for a fixed $C$. All Y contributions are nonnegative.
Further, $\|g_{\rm end}\|^2=\|p\|^2+\sum_X x=O(1)$ on every history.

At any exit fill the remaining positive defects one at a time. For a unit eigenvector $e$
of current defect $\delta'>0$ use $A(w)=A+w\sqrt{\delta'}e e_0^*$,
$g(w)=g$, $v_{\rm loc}=\Phi g$. Only the chosen defect decreases, reaching zero on
the boundary. The local numerator is proportional to $\bar w$ and the boundary
denominator is constant, so the increment has mean zero. At the terminal boundary
$d=1$ and $|\ell|=1$.

\section{Passage to one analytic disk}\label{flatten}
For fixed $n$ the number of conditional disks is bounded, including the shears and fills.
Pad each history with zero increments to a common finite length. All increments of
$(A,v)$ are bounded for this $n$: $d\ge e^{-K}$, $H\ge I/2$, and the recursion is
finite. They are Borel as maps from past phases into the disk algebra with the uniform norm.
For instance order the finite eigenvalues and apply Gram--Schmidt to successive
projected coordinate vectors, skipping zeros.

All cap inequalities have a uniform strict margin for this fixed $n$, by the active
slack, the reserve bound $\theta\le B_*/B_{m-L_0}<1$, and the passive slack.
Scale all $A$ by the same $\tau<1$ sufficiently close to one, keeping $v$ fixed.
This opens the other inequality at zero defect. The matrices now lie in a compact
subset of the open set $0<I-AA^*$, $\lambda_i(I-AA^*)<d_i$.
The ratio of the two sides of \eqref{test}, excluding $\|G\|_\infty$,
is multiplied by $\tau^{-1}$.

Here are the details of the approximation. Fix a bound on total discarded Haar mass
and split it among the finitely many levels. For each level partition past histories
according to small balls covering the range of its increments in the separable disk algebra.
Take finitely many disjoint compact cores of the partition, keeping only histories with
good earlier prefixes; the cumulative discarded mass can be made arbitrarily small.
On a core use one representative increment $W_i(w)$ from its ball. Inductively, the
center there differs from the original by at most the number of previous steps times
the ball diameter. Take the diameters sufficiently small compared with the uniform
matrix margin divided by the number of levels. Thus the new center plus the representative
disk is admissible on the core. By continuity of the new center, it stays admissible
on a small open neighborhood. Choose disjoint such neighborhoods at that level.
With a continuous cutoff $\chi_i$ supported there and equal to one on the core,
use $W_i(\chi_i w)$, and elsewhere use zero increment. Each $W_i(0)=0$.
This keeps the entire disk inside the open set, including transitions. The resulting
continuous histories approximate all three integrals in \eqref{test}: on the good set
the errors are uniformly small, and on the complement $v$ is bounded by the initial
norm plus the sum of the original levelwise bounds, while $d\ge e^{-K}$.

Approximate each increment uniformly by Laurent polynomials in the earlier phases
and strictly positive powers of its own variable. This follows by slight radial dilation
in the current variable, Taylor approximation and trigonometric approximation of the
coefficients. The compact margins persist. Retain the first phase as $\ell=z$ and
substitute $z^{N_i}$ for successive phases, with positive integers $N_i$ chosen inductively
large compared with all earlier frequencies. Each new monomial has exponent at least
$N_i/2$, hence is small for $|z|\le1-N_i^{-1/2}$. On the remaining annulus, replace
the earlier arguments by their unit phases and keep $w=z^{N_i}$ unchanged.
The difference, including the earlier center polynomial, is $O_{\rm prev}(N_i^{-1/2})$,
since earlier exponents are fixed. Induction preserves admissibility on the whole disk.
To retain the three terminal integrals, first approximate their continuous torus
integrands by trigonometric polynomials. Increasing the successive frequencies to exclude
the finitely many nontrivial resonances makes their means exact for these polynomials.

Finally put $g=Av$ on this single disk. Equation~\eqref{test} now gives
 $\|G\|_\infty\ge(\sqrt K e^{K/2}P)u^{-C}$, for a uniform constant $C$ since the three
approximation errors can be arbitrarily small for each fixed $n$.
Transposing and taking logarithms, then using \eqref{ProdRes}, proves Theorem~\ref{main}.\hfill$\square$

\section{Finite certificates for the phase curve}\label{certificates}
A log grid gives certified upper and lower linear programs for \eqref{var}.
Choose integers $l_-<l_+$, take $a=10^{l_-}$, $b=10^{l_+}$ and set
$h=\log(10)/M$. Partition $[\log a,\log b]$ into cells $I_i$ of length $h$.
For $t,s$ logarithmic coordinates the kernel is $k(|t-s|)$, where
\[
 k(t)=\log\coth(t/2),\qquad t>0 .
\]
Let $m_i$ be the mass of a cell. Both programs impose nonnegativity and the
cumulative staircase inequalities at the right limits of the cells from the left.
There is only one constraint per full decade after removing redundant prefixes.
The measures in \eqref{var} have no atoms, so cell endpoints cause no ambiguity.

For the upper program, test the true potential against uniform probability on
each target cell. The source position in a cell at index distance $d$ gives at least
\[
 L_d=h^{-1}\int_{dh}^{(d+1)h}k(t)\,dt,\qquad d=0,1,\ldots .
\]
For $d\ge1$ the minimum is at the farther endpoint; for $d=0$ it is at either
endpoint. Thus $\sum_j L_{|i-j|}m_j\le c$ is necessary.
The moment per mass is bounded above by $2e^{-\inf I_j}$.
Add a truncation error no larger than
\[
 E(a,b;c)=2a/9+2c/(\pi b).
\]
The low bound uses the staircase filled at all platforms below $a$.
The high bound uses the ray dual of mass $2/(\pi b)$, as in the proof of
Theorem~\ref{main}. All bounds apply to the positive restriction of any feasible measure.

For the lower program, distribute each $m_j$ uniformly in logarithmic coordinates
on its cell. The maximal contribution of that cell per mass to a point in the
target cell is
\[
 U_0=\frac2h\int_0^{h/2}k(t)\,dt,\qquad
 U_d=\frac1h\int_{(d-1)h}^{dh}k(t)\,dt\quad(d\ge1).
\]
Monotonicity places each maximum at the closer endpoint for distinct cells and at
the midpoint for a common cell. Therefore the inequalities
$\sum_j U_{|i-j|}m_j\le c$ imply the entire continuum potential bound: the exterior
intervals are monotone as well. The exact moment per mass is
$2(e^{-\inf I_j}-e^{-\sup I_j})/h$.

The gap between the two programs tends to zero uniformly in $c$ on positive compact
intervals. Here is a quantitative comparison. On $d h\le\sqrt h$, one has
$0\le U_d-L_d\le C$. This is immediate from $k(t)=\log(2/t)+O(t^2)$ on $0<t\le1$
and comparison of the consecutive log integrals, including the two self-integrals.
For any feasible upper vector, the mass in that window is at most
$c/k(\sqrt h+2h)=O(c/\log(1/h))$. Outside the window Jensen's inequality yields
$L_d\ge k((d+1/2)h)$, and $U_d\le k((d-1)h)$.
Using $|k'(t)|/k(t)\le1+(2t)^{-1}$ gives $U_d/L_d=1+O(\sqrt h)$ there.
Hence an upper-feasible vector, multiplied by $1/(1+\delta_h)$ with
$\delta_h=O(\sqrt h+1/\log(1/h))$, is lower-feasible. Its moment coefficients in the
lower program differ by the common factor $(1-e^{-h})/h$ from the upper ones.
Taking $h\downarrow0$, $a\downarrow0$, $b\uparrow\infty$ yields uniformly
convergent enclosures of $V(c)$, and of $H(c)$ after normalization.
This representation applies at all phase values, including a change of the active constraints.

For computation, use the primitive
\[
 \int_t^\infty k(s)\,ds=2\sum_{r\ {\rm odd}}\frac{e^{-rt}}{r^2},
 \qquad \int_0^\infty k(s)\,ds=\frac{\pi^2}{4}.
\]
For $t>0$ the sum beginning at an omitted odd $r$ is bounded above by
$2e^{-rt}/[r^2(1-e^{-2t})]$. When $M$ is a power of two, $e^{-h}$ is enclosed
by repeated square roots. Directed integer rounding gives size-controlled rational
coefficient tables. A primal feasible vector gives the lower bound; a nonnegative
dual majorant gives the upper bound. A numerical optimizer can propose vectors,
as their feasibility and final objectives can be checked in rational arithmetic.

For a finite grid in the phase variable, the chord joining any two valid lower
bounds for $V$ remains a lower bound between their phases. Monotonicity and
$V(c)/c$ nonincreasing give the upper bound
\[
 V(c)\le \min\Big\{\frac{c}{c_i}V_{\rm upper}(c_i),\
       V_{\rm upper}(c_{i+1})\Big\}\quad(c_i\le c\le c_{i+1}).
\]
This produces full-interval numerical bands as the phase mesh is refined; the exact
curve is the uniform limit of the convergent programs above.

\section{A constraint transition}
Remove the cap on the decade $[1,10)$ while retaining every other cap, and let
$\widetilde V(c)$ be that relaxed value. The onset
$c_{\rm on}=\inf\{c>0:\widetilde V(c)>V(c)\}$ satisfies
\[
              1.33951287\le c_{\rm on}\le 1.64975.
\]
The lower bound is the equilibrium test in Theorem~5 of [1]. For the upper bound,
use the relaxed one-ray certificate of the next section with $Q=1$ at $c=1.64975$
and the genuine two-band dual at the same phase. The certified gain exceeds
$6.0181\cdot10^{-11}$. For the cap shifted to $[10,100)$, both onset bounds
are multiplied by $100$. This test does not assert persistence of the strict
gap after onset or a cusp in $H$.

\section{Numerical enclosures and extremal phases}
The two-ray estimate in [1] and a mixed two-band density provide tight numerical
enclosures at selected phases. The general programs in Section~\ref{certificates}
are an independent certificate of convergence; the special densities reduce the
numerical width near the extrema.

\paragraph{One ray.}
For $Q=1$ or $10$ set
\[
 A_Q=2\sum_{10^\ell<Q}10^\ell\sqrt{1-100^\ell/Q^2},
 \qquad B_Q=\frac{2}{\pi Q}.
\]
The ray dual gives $V(c)\le A_Q+B_Q c$ for every $c$. To obtain lower bounds,
dilate the sweep identity of [1, Lemma~4] to start the ray at $Q$.
For each $a=10^\ell<Q$ place mass $a^2$ with the arcsine density on
$[a,a(1+\epsilon_a)]$ and denote the combined measure by $\mu$.
Use the ray measure of level $c$ less the sweep of $\mu$, plus $\mu$.
The ratio of the removed density to the ray density is no larger than
\[
 \frac{\pi}{c}\int \frac{t/Q}{\sqrt{1-(t/Q)^2}}\,d\mu(t).
\]
With the widths below this is less than $1/10$. On the ray the potential is $c$.
Below the ray the sweep adds the transformed kernel of [1, Lemma~4], which is no
larger than the original positive-axis kernel. On a short band
$[a,a(1+\epsilon_a)]$ the self-potential is at most
$a^2\log(8/\epsilon_a+8)$; this follows from the constant logarithmic potential of
the arcsine law and the upper bound $2a(1+\epsilon_a)$ on the kernel numerator.
Across distinct bands the kernel is no greater than
$\log((11+\epsilon_*)/(9-\epsilon_*))$, where $\epsilon_*=\max_a\epsilon_a$.

For $Q=10$ and $8\le c\le100$, use
$\epsilon_1=2^{4-\lfloor 5c/4\rfloor}$ and $\epsilon_a=10^{-25}a^2$ for $a<1$.
The self-, cross- and base-potential bounds sum to less than $c$ on each band.
For instance the main band has base at most $0.065c$, self at most
$(5c/4-1)\log 2+\log(1+\epsilon_1)$ and cross contribution less than $0.003$.
On the smaller bands the base is less than $0.007c$. The self term is largest
at $a=1/10$, and $\epsilon_*\le1/64$, so the self and cross terms sum to at most
\[
  \frac{\log(8\cdot10^{27}+8)}{100}
  +\frac{100}{99}\log\!\left(\frac{11+1/64}{9-1/64}\right)<0.85.
\]
Convexity on the gaps gives the same cap there.
For $10^j\le x<10^{j+1}$ with $j\ge1$, the tail mass through $x$ is at most
$(2c/\pi^2)\operatorname{arcosh}(10^j)<61j$. The low mass is $100/99$, so the
cumulative mass is below the cap $A_0(x)$ on every higher decade.
The gain over the bare ray is $\int 2\sqrt{1-(t/Q)^2}\,t^{-1}\,d\mu$.
On the small bands this integrand is convex, so evaluating at the center of
each band gives a lower bound. Its derivative also gives the uniform estimate
\begin{equation}\label{rayband}
 A_{10}+B_{10}c-\frac{11}{10}(\epsilon_1+10^{-26})\le V(c)\le A_{10}+B_{10}c,
 \qquad 8\le c\le100.
\end{equation}
For $Q=1$, use $\epsilon_a=10^{-25}a^2$ on all lower bands.
For $1\le c\le1.64$ the bound on each lower band is at most $0.065c+0.85<c$.
At the first ray decade the additional
mass is at most $(2c/\pi^2)\log20<1$; higher caps are larger.
For the problem with just the cap on $[1,10)$ removed this test also works at $c=1.64975$.

\paragraph{A finite band and a ray.}
Let $1<b<10$ and keep the fourteen points $a_r=10^{-r}$ with $1\le r\le14$,
initially as atoms of mass $a_r^2$. Define
\[
 W(z)=\sqrt{1-z^2}\sqrt{b^2-z^2}\sqrt{100-z^2},
 \qquad
 P(t)=A-\frac{2c}{\pi}t+\sum_{r=1}^{14}\frac{2a_r^3 W(a_r)}{a_r^2-t}.
\]
All roots defining $W$ are positive at the origin. Choose $A$ by the gap condition
\[
 \int_b^{10}
 \frac{P(x^2)\,dx}{\sqrt{(x^2-1)(x^2-b^2)(100-x^2)}}=0.
\]
The continuous density is $\pi^{-1}\Im(P(x^2)/W(x+i0))$ on the union
$[1,b]\cup[10,\infty)$ and zero elsewhere.
In the certified cases $P$ decreases on $[1,100]$ and changes sign in the gap.
The analytic function $P(z^2)/W(z)$ is the derivative of the Green potential
primitive: its boundary imaginary part gives the density and its poles give the
original atom masses. This follows by subtracting its Cauchy integral; the
endpoint singularities are integrable and the difference vanishes at infinity.
The potential on both bands is constant by the gap condition, and the
asymptotic $2ci/(\pi z)$ fixes its value at $c$ by integration from the imaginary
to the real axis. The moment is $(A+2\sum_ra_r W(a_r))/(10b)$, obtained at the origin.
The first-band mass $M_1$ is checked strictly below one.

Spread the low atoms to log-uniform measures with widths $10^{-25}a_r^2$.
The continuous potential for $x\le1/5$ is at most $xc$ since all its poles
are at least one. The sum of the smeared low potentials is less than $0.7$
there, by integrating the logarithmic singularity against a density at most
$1/(\epsilon_a a)$ in each band. For $x\ge1/5$ the smearing changes the
potential by less than $10^{-25}$, using the bounded derivative in the low
pole position. Before smearing the bound on $[1/5,1]$ and on $[b,10]$
follows by convexity between their endpoints, and it is exact on the bands.
Multiplying by $1-10^{-24}$ restores a strict potential budget.
The total moment loss of these changes is below $10^{-23}$.
The broadened atoms respect their own caps. The tail caps follow from the
tenfold potential test (all these computations have $c\le8$).

For an upper certificate, use the positive measure with density
\[
 \frac{20}{\pi b x^2}
 \sqrt{\frac{|b^2-x^2|}{|1-x^2|\,|100-x^2|}}
\]
on the same two bands. Its residual $R(x)=2/x-U^\lambda(x)$ is positive
and nonincreasing, constant equal to $\alpha\in(0,2)$ on $[1,b]$ and zero
on $[10,\infty)$. For verification its analytic derivative is
$-(20/b)(b^2-z^2)/(z^2 W(z))$; taking boundary real parts gives these statements,
including the sign on the gap. The residual vanishes at infinity.
Layer cake with the filled staircase and the potential inequality give
$V(c)\le \sum_{\ell\le0}100^\ell R(10^\ell)+c\lambda((0,\infty))$.
The difference between this bound and the unsmeared moment is at most
$2(1-M_1)+(2/9)10^{-14}$.

The companion scripts bracket $\pi$ by Machin's formula and use directed integer
rounding throughout the special-density calculations. In the gap integral use
$x^2=b^2+(100-b^2)\sin^2\theta$; on the finite band use
$x^2=1+(b^2-1)\sin^2\theta$. The resulting periodic integrands have period $\pi$.
For the specified strip width $s$ the two inequalities
\[
 b^2-1>8(100-b^2)s^2,\qquad 100-b^2>8(b^2-1)s^2
\]
keep the arguments of their radicals away from zero. For the listed trial
values they give a bound $10^5$ for the integrands on this strip. With $N$ equal
midpoints the normalized quadrature error is at most $2\cdot10^5/(e^{2sN}-1)$:
expand in Fourier series, shift contours by $s$, and sum the surviving
coefficients with index a multiple of $N$.

\paragraph{Full-period bounds.}
The rational certificates record upper and lower values of $V$ at their reported
phase nodes. Between adjacent nodes we use the lower chord and the upper lines
from Section~\ref{certificates}; concavity also gives an upper line by continuing
the preceding secant from the left or the next secant backward from the right.
The ordinate in Figure~\ref{figure} is divided by $\sqrt{2c}$ only after these
bounds are applied to $V$. Write $H_{\max}$ and $H_{\min}$ for the extremal values
over a full period. The certificates give
\[
 \begin{split}
 0.81693098446074&\le H_{\max}\le0.81693101525169,\\
 0.53072064953876&\le H_{\min}\le0.53072064953901 .
 \end{split}
\]
Every global maximizer within the displayed period lies in $(3.402,3.408)$,
and every global minimizer lies in $(34.7487,34.7492)$.
To verify these as global statements, the program tests the upper envelope at
each endpoint and each crossing of its affine branches. An affine line with
nonnegative slope, after division by $\sqrt{2c}$, has no interior maximum.
The lower bound on $H_{\max}$ uses its certified value from below at $c=3.405$.
For the lower envelope, minima are obtained by also testing $c=\beta/\alpha$
for each affine bound $\alpha c+\beta$ with $\alpha,\beta>0$.
The one-ray estimate \eqref{rayband} bounds the minimum from below over the
entire high-phase region. For the opposite inequality, take outward upper
enclosures $A^+\ge A_{10}$ and $B^+\ge B_{10}$, and put $c_*=A^+/B^+$.
The certificate verifies $34.7487<c_*<34.7492$ and uses
\[
 H_{\min}^2\le H(c_*)^2
 \le \frac{(A^++B^+c_*)^2}{2c_*}=2A^+B^+ .
\]
The last equality evaluates the affine majorant, not the response itself.
The program compares all bounds outside the two reported phase intervals, as
well as the bounds within them. It does not assume uniqueness of either extremum.
\begin{figure}[ht]
 \centering
 \includegraphics[width=0.78\linewidth]{C_response_curve.pdf}
 \caption{Certified full-period phase enclosure. A wide band indicates conservative
          bounds between certified nodes, not a statistical uncertainty.}
 \label{figure}
\end{figure}

\medskip\noindent
\textit{Verification and use of AI.} AI tools contributed to developing the arguments,
drafting the manuscript and producing the verification code. The scripts certify the
numerical bounds; they do not formally verify the analytic proofs.

\smallskip\noindent\small
[1] R. Hao, \emph{Log-periodic Green extremals and ordered defect bounds for
matrix corona inverses}, Hexagon, v1 (2026).

\smallskip\noindent
[2] S. Treil and B. D. Wick, The matrix-valued $H^p$ corona problem in the disk and polydisk,
\emph{J. Funct. Anal.} 226 (2005), 138--172. doi:10.1016/j.jfa.2005.04.010.
\end{document}